\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in,top=0.8in,bottom=0.8in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={An extra colour can increase the radius of the recolouring graph},pdfauthor={Vamshi Jandhyala}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\definecolor{inkblue}{RGB}{40,76,105}
\definecolor{rust}{RGB}{153,70,45}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\diam}{\operatorname{diam}}

\title{An extra colour can increase the radius of the recolouring graph}
\author{Vamshi Jandhyala}
\date{31 December 2026. Preprint; not peer reviewed}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
The $k$-recolouring graph $C_k(G)$ has the proper $k$-colourings of a graph $G$ as vertices, two being adjacent when
they differ at one vertex. Cambie, Cames van Batenburg and Cranston asked whether $\rad C_k(G)\ge\rad C_{k+1}(G)$
whenever both graphs are connected, and whether $\diam C_{k+1}(G)/\diam C_k(G)$ can be unbounded for fixed $k$. We
answer both. A path on $20$ vertices with two extra vertices, one joined to each parity class, has
$\rad C_3\le33$ and $\rad C_4\ge38$. Joining such graphs to a clique gives, for every fixed $k\ge3$, connected
recolouring graphs with $\rad C_{k+1}/\rad C_k$ and $\diam C_{k+1}/\diam C_k$ tending to infinity. The graphs consisting of a path and two additional vertices
are Goel's, who showed by a height argument that their $4$-recolouring graphs have quadratic diameter; what is new is
the linear bound with three colours and a lower bound that holds from every colouring, which is what the radius needs.
\end{abstract}

\section{The questions}

Recolour a graph one vertex at a time, keeping the colouring proper. With more colours available one expects every
colouring to be reachable from every other more quickly. Cambie, Cames van Batenburg and Cranston \cite{CCC26} showed
that this can fail for the diameter: their Example~13 is a $10$-vertex graph $G$ with $\diam C_3(G)=15$ and
$\diam C_4(G)=17$. For the same graph the radius goes down, from $15$ to $14$, and they wrote that they were unable to
find an analogue for radius. They asked:

\begin{quote}
\textbf{Question 15} \cite{CCC26}. Fix $k\ge3$ and let $G$ be a graph such that $C_k(G)$ and $C_{k+1}(G)$ are both
connected. Is it necessarily true that $\rad C_k(G)\ge\rad C_{k+1}(G)$?

\textbf{Question 14} \cite{CCC26}. Fix $k\ge3$. Is there a sequence of graphs $G_i$ with $\diam C_{k+1}(G_i)<\infty$
for all $i$ but $\diam C_{k+1}(G_i)/\diam C_k(G_i)\to\infty$?
\end{quote}

(In the arXiv version \cite{CCC24} they are Questions~17 and~16.) Here $C_k(G)$ is the graph whose vertices are the
proper colourings $V(G)\to\{1,\dots,k\}$, two colourings being adjacent when they differ at exactly one vertex, and
$\rad$ and $\diam$ are the radius and diameter of a connected graph.

For $m\ge2$ let $H_m$ be the path $v_0v_1\cdots v_{2m-1}$ together with two further vertices $a$ and $b$, not adjacent
to each other, where $a$ is joined to every $v_i$ with $i$ odd and $b$ to every $v_i$ with $i$ even
(Figure~\ref{fig:H}). It is bipartite, with sides
\[
L=\{a,v_0,v_2,\dots,v_{2m-2}\},\qquad R=\{b,v_1,v_3,\dots,v_{2m-1}\},
\]
each of size $s=m+1$. Goel \cite[Section~4.1]{Go26} introduced this graph (his $H_{2m}$, with $a$ and $b$
exchanged), as the fan of Bonamy, Johnson, Lignos, Patel and Paulusma \cite[Theorems~11 and~12]{BJLPP14} with its
apex split in two, and proved $\diam C_4(H_m)\ge(2m-5)^2/8$ for $m\ge3$ by bounding the distance between two colourings in which
the path colours increase and decrease cyclically. Our lower bound uses his argument, in a form that starts from an
arbitrary colouring; the three-colour bound and the answers to Questions~14 and~15 above are new.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.0,every node/.style={font=\small}]
  \foreach \i in {0,...,9} { \coordinate (v\i) at (\i*1.1,0); }
  \coordinate (a) at (4.95,1.6); \coordinate (b) at (4.95,-1.6);
  \foreach \i in {1,3,5,7,9} { \draw[rust!70] (a)--(v\i); }
  \foreach \i in {0,2,4,6,8} { \draw[inkblue!70] (b)--(v\i); }
  \draw[thick] (v0)--(v9);
  \foreach \i in {0,...,9} { \fill (v\i) circle (2pt); }
  \foreach \i in {0,2,4,6,8} { \node[above left=-1pt] at (v\i) {$v_{\i}$}; }
  \foreach \i in {1,3,5,7,9} { \node[below right=-1pt] at (v\i) {$v_{\i}$}; }
  \fill[rust] (a) circle (2.4pt) node[above] {$a$};
  \fill[inkblue] (b) circle (2.4pt) node[below] {$b$};
\end{tikzpicture}
\caption{The graph $H_5$. The counterexample to Question~15 is $H_{10}$, with a path of $20$ vertices.}
\label{fig:H}
\end{figure}

\begin{theorem}\label{thm:main}
For every $m\ge2$, both $C_3(H_m)$ and $C_4(H_m)$ are connected, and
\[
\rad C_3(H_m)\le3(m+1),\qquad \rad C_4(H_m)\ge\binom{m-1}{2}+2 .
\]
In particular $\rad C_3(H_{10})\le33<38\le\rad C_4(H_{10})$, so the answer to Question~15 is no for $k=3$.
\end{theorem}

\begin{theorem}\label{thm:allk}
Fix $k\ge3$ and let $G_{m,k}$ be $H_m$ joined to a clique on $k-3$ vertices (every clique vertex adjacent to every
vertex of $H_m$). Then $C_k(G_{m,k})$ and $C_{k+1}(G_{m,k})$ are connected, and
\[
\rad C_k(G_{m,k})\le(2k+1)(m+1),\qquad \rad C_{k+1}(G_{m,k})\ge\binom{m-1}{2}+2 .
\]
Hence for each $k\ge3$ the answer to Question~15 is no, and the answer to Question~14 is yes.
\end{theorem}

The last sentence follows because $\rad\le\diam\le2\rad$ in any connected graph, so
\[
\frac{\diam C_{k+1}(G_{m,k})}{\diam C_k(G_{m,k})}\ge\frac{\rad C_{k+1}(G_{m,k})}{2\rad C_k(G_{m,k})}
\ge\frac{\binom{m-1}{2}+2}{2(2k+1)(m+1)},
\]
and the right-hand side grows like $m/(8k+4)$.

\paragraph{The idea.} With three colours, $H_m$ is easy to move: the two sides can be recoloured wholesale, so one
colouring is within $3(m+1)$ steps of everything. With four colours there is a colouring in which $a$ and $b$ share a
colour and the path carries the other three colours in the order $0,1,2,0,1,2,\dots$. Neither $a$ nor $b$ can move
until one parity class of the path has lost a colour, and a three-coloured path changes only slowly: in the language
of heights, each move changes one height by $2$, and the starting heights climb steadily from one end of the path to
the other while the heights at which $a$ or $b$ becomes free are almost flat. Flattening costs about $m^2/2$ moves. Any
proposed centre of $C_4(H_m)$ can be matched with such a colouring that is far from it.

\section{Three colours}

\begin{lemma}\label{lem:three}
Let $T$ be the $3$-colouring of $H_m$ that gives every vertex of $L$ colour $A$ and every vertex of $R$ colour $B$.
Every proper $3$-colouring of $H_m$ can be recoloured to $T$ in at most $3s$ steps. In particular $C_3(H_m)$ is
connected and $\rad C_3(H_m)\le3s=3(m+1)$.
\end{lemma}

\begin{proof}
Let $Z$ be the third colour and let $x$ and $y$ be the colours of $a$ and $b$. Every path vertex is adjacent to $a$ or
to $b$; the odd ones avoid $x$ and the even ones avoid $y$. Since $L$ and $R$ are independent sets, a vertex of $L$
may be given any colour absent from $R$, and vice versa.

\emph{Case $x\ne B$.} If $x=y$, the path avoids $x$ and so alternates between the other two colours; recolour $b$
to the colour of the odd path vertices (one step). Now $R$ avoids $x$. Recolour $L$ to $x$ (at most $s-1$ steps, as
$a$ already has $x$), then $R$ to $B$ (legal since $x\ne B$; at most $s$ steps), then $L$ to $A$ (at most $s$ steps).
The total is at most $3s$.

\emph{Case $y\ne A$.} Symmetric: bring $R$ to $y$, then $L$ to $A$, then $R$ to $B$.

\emph{Case $x=B$ and $y=A$.} The even path vertices avoid $A$ and $a$ has $B$, so $L$ uses only $B$ and $Z$; likewise
$R$ uses only $A$ and $Z$. Let $l$ and $r$ be the numbers of vertices coloured $Z$ in $L$ and in $R$. If $r\le l$,
recolour the $Z$-vertices of $R$ to $A$ (their neighbours lie in $L$ and use only $B$ and $Z$, and a proper colouring
puts no $Z$ next to $Z$), then $L$ to $Z$, then $R$ to $B$, then $L$ to $A$. This costs at most
$r+(s-l)+s+s\le3s$. If $l<r$, recolour the $Z$-vertices of $L$ to $B$, then $R$ to $Z$, then $L$ to $A$, then $R$ to
$B$, at cost at most $l+(s-r)+s+s<3s$.
\end{proof}

\section{Four colours}

\begin{lemma}\label{lem:conn4}
$C_4(H_m)$ is connected.
\end{lemma}

\begin{proof}
Call a colouring \emph{split} if it is constant on $L$ and constant on $R$. Any two split colourings are joined in
$C_4(H_m)$: with four colours there is always a colour unused by both sides, and one side at a time can be moved
through it. It remains to reach a split colouring. If $a$ and $b$ have different colours $x$ and $y$, then $R$ avoids
$x$ and $L$ avoids $y$, so recolour $L$ to $x$ and then $R$ to $y$. If they have the same colour $c$, the path uses
the other three colours. The $3$-colourings of a path are connected (induct along the path: follow a sequence for the
path without its last vertex, first moving the last vertex to the third colour whenever its neighbour is about to take
its colour), so the path can be brought, with $a$ and $b$ fixed, to an alternating $2$-colouring. Then recolour $b$ to
the colour of the odd path vertices, and we are in the first case.
\end{proof}

The lower bound uses heights on a $3$-coloured path. Cereceda, van den Heuvel and Johnson \cite{CvdHJ11}
analyse $3$-recolouring through weights of cycles, Johnson, Kratsch, Kratsch, Patel and Paulusma
\cite[Lemmas~7 and~8]{JKKPP16} bound recolouring distances by heights, and Goel \cite[Lemma~4.2]{Go26} uses heights on
the path of $H_m$. Identify three
colours with $\mathbb Z/3$. A \emph{height function} for a proper $3$-colouring $\gamma$ of the path is an integer
sequence $h_0,\dots,h_{2m-1}$ with $h_i\equiv\gamma(v_i)\pmod3$ and $|h_{i+1}-h_i|=1$ for all $i$; one exists for
every proper colouring, since consecutive colours differ by $\pm1$ modulo $3$.

\begin{lemma}\label{lem:height}
Suppose a path vertex $v_i$ is recoloured and the path stays properly coloured with the same three colours. Then the
height function can be updated by changing $h_i$ alone, by $\pm2$ (compare \cite[Lemma~4.2]{Go26}).
\end{lemma}

\begin{proof}
With three colours, $v_i$ can change only if its neighbours on the path all have one colour. An interior neighbour
pair has heights in $\{h_i-1,h_i+1\}$, which are different modulo $3$, so the two neighbours have equal heights $g$.
The new colour is the third residue, $2g-h_i\pmod 3$, and replacing $h_i$ by $2g-h_i=h_i\pm2$ keeps both differences
equal to $1$. At an end of the path the same holds with the single neighbour's height as $g$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={font=\small}]
  \draw[->,gray] (-0.3,0)--(10.2,0) node[right] {$i$};
  \draw[->,gray] (0,-0.2)--(0,5.2) node[above] {height};
  \draw[inkblue,thick] (0.0,0.00) -- (0.5,0.25) -- (1.0,0.50) -- (1.5,0.75) -- (2.0,1.00) -- (2.5,1.25) -- (3.0,1.50) -- (3.5,1.75) -- (4.0,2.00) -- (4.5,2.25) -- (5.0,2.50) -- (5.5,2.75) -- (6.0,3.00) -- (6.5,3.25) -- (7.0,3.50) -- (7.5,3.75) -- (8.0,4.00) -- (8.5,4.25) -- (9.0,4.50) -- (9.5,4.75);
  \foreach \i in {0,...,19} { \fill[inkblue] (\i*0.5,\i*0.25) circle (1.5pt); }
  \draw[rust,thick] (0.0,2.00) -- (0.5,1.75) -- (1.0,2.00) -- (1.5,1.75) -- (2.0,2.00) -- (2.5,1.75) -- (3.0,2.00) -- (3.5,1.75) -- (4.0,2.00) -- (4.5,2.25) -- (5.0,2.50) -- (5.5,2.75) -- (6.0,2.50) -- (6.5,2.75) -- (7.0,2.50) -- (7.5,2.75) -- (8.0,2.50) -- (8.5,2.75) -- (9.0,2.50) -- (9.5,2.75);
  \node[inkblue] at (8.3,5.0) {start: $h_i=i$};
  \node[rust] at (8.3,2.15) {first moment $a$ or $b$ can move};
  \foreach \x/\l in {0/0,4.5/9,5/10,9.5/19} { \draw[gray] (\x,-0.07)--(\x,0.07); \node[below] at (\x,-0.07) {\l}; }
\end{tikzpicture}
\caption{Heights on the path of $H_{10}$. Each move changes one height by $2$. Just before $a$ or $b$ first moves, heights of
opposite parity differ by at most $3$, so the steep start has to be flattened into a narrow band, at any height. The
orange profile is one example; reaching it costs $\binom{9}{2}=36$ moves, and no band is cheaper.}
\label{fig:heights}
\end{figure}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:main}]
Let $F$ be any proper $4$-colouring of $H_m$; we find a colouring $S$ with $d(S,F)\ge\binom{m-1}{2}+2$. Choose a
colour $c$ different from $F(a)$ and $F(b)$, call the other three colours $0,1,2$, and let $S$ give $a$ and $b$ the
colour $c$ and give $v_i$ the colour $i\bmod3$. This is proper, with height function $h_i=i$.

Follow any recolouring sequence from $S$ to $F$. Both $a$ and $b$ must change at some point, since $F(a),F(b)\ne c$.
Until the first time one of them changes, both keep colour $c$; every path vertex is adjacent to $a$ or $b$, so the
path stays in the colours $0,1,2$ and, by Lemma~\ref{lem:height}, each path move changes one height by $\pm2$.

Consider the moment just before the first change of $a$ or $b$, say of $a$ to a colour $d$. Then $d\ne c$, so
$d\in\{0,1,2\}$, and no odd path vertex has colour $d$. Along the odd indices the heights change by $0$ or $\pm2$ at
each step; if their range were $4$ or more they would take three values $u,u+2,u+4$, which are all three residues,
and so all three colours would appear on the odd vertices. Hence the odd heights lie in an interval $[u,u+2]$ (this is the argument of \cite[Lemma~4.3]{Go26}). Each
even height differs by $1$ from a neighbouring odd height, so it lies in $[u-1,u+3]$, and any odd height and any even
height differ by at most $3$. The same holds, with the parities exchanged, if $b$ moves first.

Now pair the path vertices as $(v_{m-1-t},v_{m+t})$ for $0\le t\le m-1$. These pairs partition the path, and the two
indices in a pair differ by $2t+1$, so they have opposite parities. Their heights start $2t+1$ apart and, just before that first change, are at most
$3$ apart; each move at a vertex of the pair changes the absolute gap by at most $2$. So the pair needs at least $t-1$ moves when
$t\ge1$ (Goel \cite[Lemma~4.4]{Go26} sums the height changes over such reflected pairs to get a bound of order
$m^2/8$ between two fixed colourings; counting moves pair by pair gives the exact first-stage count), and the path needs at least
\[
\sum_{t=2}^{m-1}(t-1)=\binom{m-1}{2}
\]
moves before $a$ or $b$ first changes (Figure~\ref{fig:heights}). Adding the moves of $a$ and $b$ themselves gives
$d(S,F)\ge\binom{m-1}{2}+2$. As $F$ was arbitrary, every vertex of $C_4(H_m)$ has eccentricity at least this, which
is the claimed bound on the radius.
\end{proof}

\begin{remark}
For $m\le10$ a breadth-first search over the $3$-colourings of the path shows that the first moment at which $a$ or
$b$ can move comes after exactly $\binom{m-1}{2}$ path moves, so the pairing argument loses nothing at that stage.
For $H_{10}$ the same search over all $106{,}272$ proper $3$-colourings shows that the colouring $T$ of
Lemma~\ref{lem:three} has eccentricity exactly $33$ in $C_3(H_{10})$.
\end{remark}

\section{Every number of colours}

\begin{proof}[Proof of Theorem~\ref{thm:allk}]
Write $Q$ for the clique. In a $k$- or $(k+1)$-colouring of $G_{m,k}$ the clique uses $k-3$ distinct colours and
$H_m$ avoids them, so while the clique is fixed, $H_m$ is coloured from $3$, respectively $4$, colours, and its moves
are legal in $G_{m,k}$. By Lemmas~\ref{lem:three} and~\ref{lem:conn4}, any colouring can be brought, without touching
$Q$, to one that is constant on $L$ and on $R$; with $k$ colours this takes at most $3s$ steps.

Such a colouring has $k-1$ \emph{groups}, namely $L$, $R$ and the single clique vertices, with distinct colours. Each group is an independent set, and a group may be moved, one vertex at a time, to any colour held by no other
group. Fix a target assignment of distinct colours to the groups and treat the groups in turn. If the target colour
of the current group is held by another group, that group has not been treated (the targets are distinct), so first
move it to a colour held by no group, which exists since there are at least $k$ colours and $k-1$ groups; then move
the current group to its target. Each group costs at most $2s$ steps. This shows that both recolouring graphs are
connected and that with $k$ colours every colouring is within $3s+2(k-1)s=(2k+1)s$ steps of the target, which bounds
the radius.

For the lower bound with $k+1$ colours, given $F$ choose $c\notin\{F(a),F(b)\}$, give $Q$ any $k-3$ distinct colours
other than $c$, give $a$ and $b$ the colour $c$, and colour the path periodically with the remaining three colours.
Until the first move off the path, the path uses only these three colours. If that first move is at $a$ or $b$, the
argument of Theorem~\ref{thm:main} applies unchanged. If it is at a clique vertex, its new colour is absent from the
whole of $H_m$; it is not $c$ and not a clique colour, so it is one of the three path colours, missing from the whole
path and in particular from one parity class, and the same height count applies. Either way at least
$\binom{m-1}{2}$ path moves come first, and $a$ and $b$ must still both change.
\end{proof}

\begin{remark}
For $k=3$ the graph $G_{m,3}$ is $H_m$, and Theorem~\ref{thm:main} strengthens the upper bound of
Theorem~\ref{thm:allk}. The bounds there are far from tight for large $k$; we have
not tried to find the smallest counterexample for each $k$, nor the exact radii.
\end{remark}

\paragraph{Data and code.} The breadth-first checks of the remark in Section~3 are in the folder
\texttt{recolouring-radius-grows} of the repository
\url{https://github.com/jvvk/mathematics}, tag \texttt{recolouring-radius-grows-v1}, archived as
\href{https://doi.org/10.5281/zenodo.25831894}{doi:10.5281/zenodo.25831894}. The proofs do not depend on them.

\section*{Acknowledgement and use of AI}
The author used AI tools in this work. OpenAI's Codex (GPT-6.3-Astra) found the graphs $H_m$ and $G_{m,k}$ and the
proofs of both theorems; we learned of Goel's earlier use of $H_m$ \cite{Go26} from a referee report written by Codex
before release. Anthropic's Claude (Opus~5.5) checked the proofs, wrote the independent breadth-first checks
and drafted the text. The author is responsible for the content.

\end{document}